\documentclass[12pt,a4paper]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amssymb}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\title[The modeling conjecture]{The modeling conjecture for quantum permutation groups}
\author{T. Banica and GPT 6.2}
\date{}
\begin{document}
\begin{abstract}
We prove the inner faithfulness conjecture for the universal flat matrix model of $S_N^+$, in the remaining cases $N=6,7,8,9$. In fact, a single flat representation suffices for inner faithfulness for every $N\neq4$, and 2 suffice at $N=4$. Our proof uses a completion method for matrix models, based on the integral Birkhoff theorem, together with a classical result of Dekker on free products of cyclic groups, and the topological generation theorem of Brannan, Chirvasitu and Freslon.
\end{abstract}
\maketitle

\section*{Introduction}
The quantum permutation group $S_N^+$ of Wang \cite{wang} is the compact quantum group whose algebra of continuous functions is given by
\[
C(S_N^+)=C^*\left(u_{ij}\ \bigg|\ u_{ij}=u_{ij}^*=u_{ij}^2,\ \sum_j u_{ij}=\sum_j u_{ji}=1\right)
\]
with $i,j=1,\ldots,N$, and with coproduct $\Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj}$. We use the compact quantum group formalism of \cite{woronowicz}, and the full $C^*$-algebra throughout. Such a matrix $u$ is called a magic unitary. Let $X_N$ be the compact space of magic unitaries $P=(P_{ij})$ having as entries rank-one projections in $M_N(\mathbb C)$. The universal flat model, introduced in \cite{flat}, is the representation
\[
\pi_N:C(S_N^+)\to M_N(C(X_N)),\qquad \pi_N(u_{ij})(P)=P_{ij}
\]
The question of whether this representation is inner faithful, meaning that it does not factor through the algebra of a proper compact quantum subgroup of $S_N^+$, was raised in \cite{flat}. Brannan, Chirvasitu and Freslon proved inner faithfulness for $N\leq5$ and $N\geq10$ in Corollary 4.9 of \cite{bcf}. The cases $N=6,7,8,9$ remained open.

Our first result settles the remaining cases:
\begin{theorema}
The universal flat model of $S_N^+$ is inner faithful, for every $N\geq1$. At $N=4$ the model is faithful as well.
\end{theorema}
The statement at $N=4$ is the known Pauli model result \cite{pauli}, included here to match the original formulation of the conjecture. The new ingredient for the other cases is to start with a representation which is not necessarily flat, but which maps the generators to projections of dimension at most 1. Such a representation can be completed to a flat representation by adding suitable classical permutation characters.

In addition, the proof gives the following improvement of the finite-dimensional inner faithfulness result in \cite{bcf}:
\begin{theoremb}
For every $N\geq1$ with $N\neq4$ there exists an inner faithful flat representation
\[
\pi:C(S_N^+)\to M_N(\mathbb C)
\]
At $N=4$ there exist 2 flat representations whose direct sum is inner faithful.
\end{theoremb}
We refer to \cite{quasiflat} for background on the modeling problem, and to \cite{faross,joziak,jung,sinkhorn} for related developments concerning models of quantum permutations and topological generation.

The construction uses a 2-dimensional representation of a group dual subgroup of $S_N^+$, completed by classical permutation characters chosen so that the Hopf image contains $S_N$. In particular the Hopf $*$-algebra of $S_N^+$ is inner unitary for all $N$, which was previously open for $N=6,7,8,9$. The bound of 3 flat representations for $N\geq10$ in \cite{bcf} is thereby reduced to 1.

\smallskip
\noindent{\em Acknowledgments.} This note is short, but the story behind it is long. We would like to thank Ion Nechita and Claude for keeping us informed on their heavy work on the quantum Sinkhorn algorithm \cite{failure}, originally suggested in \cite{flat} as a natural way of proving the conjecture. Also, talking heavy work on this conjecture, and related questions, we have our own too, and we will report on that later \cite{universal}. We would also like to thank Claude for the 1-model construction in the proof of Theorem B.

\section*{Proof of Theorem A}
For a representation $\rho:C(G)\to B$ of the algebra of a compact quantum group, its Hopf image is the smallest compact quantum subgroup $H\subset G$ through which $\rho$ factorizes, in the sense of \cite{hopf}. In particular the Hopf image of a direct sum of representations is the quantum subgroup generated by their Hopf images. For $G=S_N^+$, write $G_u\subset G$ for the Hopf image of the universal flat model $\pi_N$. Each flat representation is an evaluation of $\pi_N$, so the Hopf image of any flat representation, or any direct sum of such representations, is contained in $G_u$.

Our first observation is a completion result, in the spirit of the covering arguments in \cite{finite,uniform}. We use dimension for the dimension of the range of a projection.
\begin{proposition}\label{completion}
Let $\rho:C(S_N^+)\to M_K(\mathbb C)$ be a unital representation satisfying
\[
\dim\rho(u_{ij})\leq1
\]
for all $i,j$. Then $K\leq N$, and $\rho$ is a direct summand of a flat representation of $C(S_N^+)$.
\end{proposition}
\begin{proof}
Put $R_{ij}=\dim\rho(u_{ij})$. Since the projections in each row and column of a magic unitary are mutually orthogonal and sum to the identity, the entries of $R$ are 0 or 1, and its row and column sums are $K$. In particular $K\leq N$. The complementary matrix $\mathbb I-R$, where $\mathbb I$ is the all-one matrix, has row and column sums $N-K$. By the integral Birkhoff theorem we can write
\[
\mathbb I-R=P_1+\ldots+P_{N-K}
\]
with $P_a$ permutation matrices. Indeed, the bipartite graph of the complementary matrix is regular, so Hall's theorem gives a perfect matching whenever its degree is positive. Removing the matching and iterating gives the required decomposition. Let $\chi_a$ be the characters of $C(S_N^+)$ corresponding to the permutation matrices $P_a$. Then the representation
\[
\pi=\rho\oplus\chi_1\oplus\ldots\oplus\chi_{N-K}
\]
has size $N$ and the dimension matrix of its generator images is $R+\sum_a P_a=\mathbb I$. Thus $\pi$ is flat.
\end{proof}

The Hopf image of a permutation character $\chi_g$ is the cyclic subgroup generated by $g$. It follows in particular that $S_N\subset G_u$, by completing each permutation character to a flat representation. We next use group dual subgroups, or tori, as in \cite{bichon,tori}. The advantage of these subgroups is that we can make use of low-dimensional unitary representations of ordinary discrete groups.

\begin{proposition}\label{torus}
For any decomposition $N=n_1+\ldots+n_r$ with $n_i\geq2$, the standard block-circulant quantum subgroup
\[
\widehat{\mathbb Z_{n_1}*\ldots*\mathbb Z_{n_r}}\subset S_N^+
\]
is contained in the Hopf image of a single flat representation of $C(S_N^+)$.
\end{proposition}
\begin{proof}
Write $\Gamma=\mathbb Z_{n_1}*\ldots*\mathbb Z_{n_r}$, with canonical generators $g_k$ of orders $n_k$. The standard embedding $\widehat\Gamma\subset S_N^+$ is given by the block-diagonal magic unitary, whose $k$-th block has entries $e_{k,a-b}$, with indices modulo $n_k$, where
\[
e_{ka}=\frac{1}{n_k}\sum_{b=0}^{n_k-1}w_k^{-ab}g_k^b,\qquad w_k=e^{2\pi i/n_k}
\]
are the spectral projections of $g_k$. These projections generate $C^*(\Gamma)$ by Fourier inversion. Also $\Delta(e_{ka})=\sum_b e_{kb}\otimes e_{k,a-b}$, because $g_k$ is group-like. Thus the associated surjection $q:C(S_N^+)\to C^*(\Gamma)$ is a compact quantum group quotient.

By Theorem 2 of \cite{dekker}, the group $\Gamma$ embeds into $SO_3\simeq PU_2$. Lift the image of each $g_k$ to a unitary $V_k\in U_2$. Since its projective order is $n_k$, we have $V_k^{n_k}$ scalar, so multiplying $V_k$ by a scalar of modulus 1 we can arrange $V_k^{n_k}=1$. By the free product property this gives a representation $\Gamma\to U_2$, faithful because its projectivization is faithful. Each $V_k$ has 2 distinct eigenvalues, since its projective order is at least 2, and these eigenvalues are $n_k$-th roots of unity. Consequently the associated representation $\sigma:C^*(\Gamma)\to M_2(\mathbb C)$ maps each spectral projection $e_{ka}$ to a projection of dimension at most 1.

The representation $\sigma$ is inner faithful, because Hopf quotients of the group algebra come from group quotients, by linear independence of distinct group-like elements, and the unitary group representation has trivial kernel. Hence $\rho=\sigma q$ has Hopf image $\widehat\Gamma$. Its generator images have dimension at most 1, so Proposition \ref{completion} completes it to a flat representation whose Hopf image contains $\widehat\Gamma$.
\end{proof}

We can now prove Theorem A. The cases $N\leq5$ are covered by \cite{bcf}, with faithfulness at $N=4$ following from \cite{pauli}. For $N\geq6$, use Proposition \ref{torus} with the decomposition $N=2+2+(N-4)$. We obtain
\[
\widehat{\mathbb Z_2*\mathbb Z_2*\mathbb Z_{N-4}}\subset G_u
\]
Quotienting the discrete group by the relation that its last generator is the identity gives the quantum subgroup
\[
\widehat{\mathbb Z_2*\mathbb Z_2}\subset G_u
\]
which acts on the first 4 points and fixes the others. Since $S_N\subset G_u$, the standard $S_4$ acting on the first 4 points is contained in $G_u$ too. By the maximality of the inclusion $S_4\subset S_4^+$, see \cite{four}, and the nonclassicality of $\widehat{\mathbb Z_2*\mathbb Z_2}$, we have
\[
S_4^+=\langle S_4,\widehat{\mathbb Z_2*\mathbb Z_2}\rangle\subset G_u
\]
Here the brackets denote topological generation of compact quantum groups. Finally, by Corollary 3.4 of \cite{bcf}, with the standard embedding of $S_4^+$ fixing $N-4$ points, we have
\[
S_N^+=\langle S_N,S_4^+\rangle\subset G_u
\]
and hence $G_u=S_N^+$, as required. This proves Theorem A.

Observe that the order of the 2 operations is important. We first complete a 2-dimensional model of the torus without singleton blocks, and only then pass to a smaller torus fixing points. On a singleton block the generator image in a 2-dimensional model would be the identity, of dimension 2, so direct completion of that model would not work.

\section*{Proof of Theorem B}
We first recall the existence of a single classical flat model having Hopf image $S_N$, as in \cite{quasiflat}. For $N\geq2$, let $c=(1\ 2\ \ldots\ N)$ and $s=(1\ 2)$, and consider the representation
\[
\pi_1=\bigoplus_{a=0}^{N-1}\chi_{sc^a}:C(S_N^+)\to M_N(\mathbb C)
\]
where $\chi_g$ is evaluation at the permutation $g\in S_N$. For any $i,j$ there is exactly 1 $a$ such that $sc^a(j)=i$, so the image of $u_{ij}$ has dimension 1. This proves flatness. Moreover the permutations $sc^a$ generate $S_N$, since they include $s$ and $sc$, and $s,c$ generate $S_N$. Thus the Hopf image of $\pi_1$ is $S_N$. At $N=1$ the unique character is flat and has the same property.

For $N\leq3$ we have $S_N^+=S_N$, so $\pi_1$ itself is inner faithful. For $N=4$ the 2-model statement follows from the proof of Theorem 4.11 of \cite{bcf}. We now construct a single inner faithful flat representation for all $N\geq5$.

The proof of Proposition \ref{completion} allows us to prescribe a permutation $g$ whose permutation matrix is supported on the zero entries of $R$. Indeed, after subtracting this permutation matrix from $\mathbb I-R$, the remaining matrix is still regular, with row and column sums $N-K-1$, and can be decomposed as before. Thus the resulting flat representation has Hopf image containing both the Hopf image of $\rho$ and the permutation $g$.

We use the representation $\rho$ of size 2 in the proof of Proposition \ref{torus}. On a block of size $n$, the nonzero entries of its dimension matrix are precisely those given by 2 distinct cyclic shifts, corresponding to the 2 eigenvalues of the associated unitary. Outside the diagonal blocks all the entries of $R$ are zero. Moreover the Hopf image of $\rho$ contains the classical subgroup generated by the cyclic rotations of each block, obtained by abelianizing $\Gamma$.

We will use the elementary fact that the transpositions along the edges of a connected graph on $N$ vertices generate $S_N$. Indeed, transpositions along a path generate the transposition of its endpoints, and hence connectivity gives all transpositions.

First take $N\geq6$, with the decomposition $N=2+2+m$, where $m=N-4$. Denote the blocks by
\[
A=\{a_1,a_2\},\qquad B=\{b_1,b_2\},\qquad C=\{c_0,\ldots,c_{m-1}\}
\]
and write $r_C=(c_0\ \ldots\ c_{m-1})$. The Hopf image of $\rho$ contains the permutations $(a_1a_2)$, $(b_1b_2)$ and $r_C$. We construct a permutation $g$ supported on the zero entries of $R$ such that
\[
\langle (a_1a_2),(b_1b_2),r_C,g\rangle=S_N
\]
For $m=2$, we take the permutation given by
\[
\begin{array}{|c|c|c|c|c|c|c|}
\hline
x&a_1&a_2&b_1&b_2&c_0&c_1\\ \hline
g(x)&b_1&c_0&c_1&a_1&a_2&b_2\\ \hline
\end{array}
\]
All the moves are between distinct blocks, so the compatibility with $R$ is automatic. Conjugating $(a_1a_2)$ and $(b_1b_2)$ by $g$ gives the transpositions $(b_1c_0)$ and $(c_1a_1)$. Together with the transpositions on the 3 blocks, these give a connected graph.

For $m\geq3$, choose a cyclic shift $t$ on $C$ supported on the zero entries of $R$. Such a shift exists, since only 2 of the $m$ shifts are forbidden. We take
\[
\begin{array}{|c|c|c|c|c|c|c|c|}
\hline
x&a_1&a_2&b_1&b_2&c_{-t}&c_{1-t}&c_{2-t}\\ \hline
g(x)&c_0&c_1&a_1&c_2&a_2&b_1&b_2\\ \hline
\end{array}
\]
with the remaining values given by $g(c_{j-t})=c_j$ for $3\leq j\leq m-1$, the indices of $C$ being taken modulo $m$. The moves within $C$ use the chosen shift, and all other moves are between distinct blocks. Thus the permutation is supported on the zero entries of $R$.

Conjugating $(a_1a_2)$ and $(b_1b_2)$ by $g$, and $(a_1a_2)$ by $g^{-1}$, gives the transpositions
\[
(c_0c_1),\qquad (a_1c_2),\qquad (b_1c_{-t})
\]
Conjugating $(c_0c_1)$ by powers of $r_C$ gives the transpositions on the successive edges of $C$. Together with the transpositions on $A,B$ and the 2 transpositions connecting them to $C$, these again give a connected graph. This proves the generation assertion.

In both cases we can therefore complete $\rho$ to a flat representation whose Hopf image contains $S_N$ and $\widehat{\mathbb Z_2*\mathbb Z_2*\mathbb Z_m}$. Exactly as in the proof of Theorem A, this Hopf image is $S_N^+$.

It remains to deal with $N=5$. Here we use the decomposition $5=2+3$, with blocks $A=\{a_1,a_2\}$ and $C=\{c_0,c_1,c_2\}$. Choose a cyclic shift $t$ on $C$ supported on the zero entries of $R$, as above, and take
\[
\begin{array}{|c|c|c|c|c|c|}
\hline
x&a_1&a_2&c_{-t}&c_{1-t}&c_{2-t}\\ \hline
g(x)&c_0&c_1&a_1&a_2&c_2\\ \hline
\end{array}
\]
This permutation is compatible with $R$. Its conjugation of $(a_1a_2)$ gives $(c_0c_1)$, and the latter, together with the cyclic rotation of $C$, generates the full symmetric group on $C$. Conjugating this symmetric group by $g$ gives the symmetric group on $g(C)=\{a_1,a_2,c_2\}$. These 2 symmetric groups generate $S_5$, again by connectivity of the transposition graph. Thus the completion has Hopf image containing $S_5$ and the nonclassical subgroup $\widehat{\mathbb Z_2*\mathbb Z_3}$. By maximality of $S_5\subset S_5^+$, see \cite{easiness,izumi,jones}, the Hopf image is $S_5^+$. This proves Theorem B.

\end{document}